\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage[textwidth=154mm,top=24mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage{xcolor}

\definecolor{navy}{HTML}{174A82}
\definecolor{pine}{HTML}{006051}
\definecolor{wine}{HTML}{78283A}

\usepackage[colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=wine,
  pdftitle={A Sharp Commutator Bound at Fixed Quantum Affinity},
  pdfauthor={Samuil Petkov}]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\dd}{\mathrm{d}}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries A Sharp Commutator Bound at Fixed Quantum Affinity\par}
\vspace{7pt}
{\large Samuil Petkov\par}
\vspace{2pt}
{\small \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France\par}
{\small\href{mailto:samuil.petkov@ens.psl.eu}{\texttt{samuil.petkov@ens.psl.eu}}\par}
\vspace{3pt}
{\small 30 December 2026\par}
\end{center}
\newcommand{\E}{\mathbb E}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert_1}
\newcommand{\Id}{\mathbf{1}}
\begin{abstract}
The quantum affinity of two states is the trace of the product of their
square roots. Reversing the factors preserves the trace but can change
the product. How large can this change be? For distinct, full-rank states in
finite dimension we determine the full range of the trace norm of the
difference at fixed affinity and a fixed symmetric combination of the
two directed chi-squared divergences. Two-level states attain the
maximum. A third level shared by both states gives every smaller value.
\end{abstract}

\section{How far from commuting?}

For two probability vectors, the sum of the geometric means of
corresponding entries measures their overlap. For two quantum states,
a common eigenbasis would give us two such probability vectors.
When no such basis exists, we can still compare the states by taking
their positive square roots.

Throughout, $\rho$ and $\sigma$ are distinct positive definite matrices
of trace one on a finite-dimensional complex Hilbert space.
Write $S=\sqrt\rho$ and $T=\sqrt\sigma$ for their positive square roots.
We measure the overlap by the \emph{quantum affinity} $b$~\cite{LZ}
and the difference between the products by the full trace norm $C$
of the commutator,
\[
 b=\Tr(ST),\qquad C=\norm{ST-TS},\qquad \norm{M}=\Tr\sqrt{M^*M}.
\]
Thus $C=0$ precisely when the states admit a common orthonormal eigenbasis.
In that basis $b$ reduces to the classical overlap. In general $0<b<1$,
since $b=\Tr(T^{1/2}ST^{1/2})>0$ and $2(1-b)=\Tr((S-T)^2)>0$.

We also measure the discrepancy between the states in each direction.
Among the quantum chi-squared divergences~\cite{Temme}, we use
\[
 X=\Tr(\rho^2\sigma^{-1})-1,\qquad Y=\Tr(\sigma^2\rho^{-1})-1.
\]
Both are positive, since $X=\Tr((\rho-\sigma)\sigma^{-1}(\rho-\sigma))$
and likewise for $Y$. We combine the two numbers into a single parameter,
\[
  \phi=\frac{XY}{(\sqrt X+\sqrt Y)^2},\qquad k=(1+\phi)^{-1/2}.
\]
We will show that $k$ is the least possible affinity at the given $\phi$.

\begin{theorem}\label{t:main}
For every $0<k\le b<1$, let $B$ be the positive root of
\[
  (k^{-2}-1)B^2=(1-b)(1+B).
\]
Among pairs of states with the prescribed values $k,b$,
\[
  \boxed{\quad\max C^2=4(1-b)(b-B).\quad}
\]
A pair of qubits \textup{(}two-level states\textup{)} attains the maximum.
Every smaller nonnegative value occurs in dimension three.
\end{theorem}

\newpage
\section{What the overlap tells us}

At the smallest affinity $b=k$, the equation for $B$ gives $B=k$,
so the two states must commute. At every larger admissible affinity,
both commuting and noncommuting pairs exist. In fact, the examples in
Section~\ref{s:qubits} have $X=Y=4\phi$ throughout the interval. The
maximum with two separately prescribed, unequal values of $X$ and $Y$
is outside the scope of the theorem.

\subsection*{A first estimate using only the affinity}
Since $\Tr(S^2)=\Tr(T^2)=1$, the general commutator bound
of Wenzel and Audenaert~\cite{WA} gives $C\le 2$. Knowledge of the
overlap already improves this estimate. Write $F=\norm{ST}$ for the
root fidelity. We use the unsquared quantities $b$ and $F$ as in
Cree and Sikora~\cite{CS}. Wilde~\cite{Wilde} uses their squares.
In our convention the known fidelity bounds~\cite{AN,IRS} read
\[ b\le F\le\sqrt b. \]

The following test extracts the difference between $ST$ and $TS$.
For any square matrix $A$, write $J=(A-A^*)/(2\mathrm i)$
for its Hermitian imaginary part. Let $H$ act as $+1$ on the
nonnegative eigenspaces of $J$ and as $-1$ on the others.
Then $\Tr(HJ)=\norm{J}$, and $H^*=H$, $H^2=\Id$. Thus
$U_\theta=\cos\theta\,\Id+\mathrm i\sin\theta\,H$ is unitary and
\begin{equation}\label{e:test}
 \operatorname{Re}\Tr(U_\theta^*A)
 =\cos\theta\,\operatorname{Re}\Tr A+\sin\theta\,\norm{J}.
\end{equation}
For $A=ST$, the two coefficients are $b$ and $C/2$. By the variational
formula for the trace norm~\cite{Wilde}, the left side is at most $F$.
Maximizing over $\theta$ gives
\[
 b^2+C^2/4\le F^2\le b,\qquad C^2\le 4b(1-b).
\]
Theorem~\ref{t:main} tells us exactly how much the extra information
in $k$ improves this estimate. The reduction in the upper bound is
$4(1-b)B$. We will use the same test~\eqref{e:test} with a matrix
that also records the two divergences.

\subsection*{A classical representation}
Choose orthonormal eigenbases $\rho u_i=p_i u_i$ and
$\sigma v_j=q_j v_j$. Write $L_{ij}=\langle u_i,v_j\rangle$.
The Nussbaum--Szko\l a distributions~\cite{NS} are
\[
 P_{ij}=p_i|L_{ij}|^2,\qquad Q_{ij}=q_j|L_{ij}|^2.
\]
They are probability distributions because each row and column of $L$
has squared norm one. The ratio $x_{ij}=p_i/q_j$ is defined even where
$L_{ij}=0$. With expectation taken under $Q$, we obtain
\begin{equation}\label{e:moments}
 \E x=1,\quad \E x^2=1+X,\quad \E x^{-1}=1+Y,\quad \E\sqrt{x}=b .
\end{equation}
For instance, $\E x^2=\sum_{ij}p_i^2q_j^{-1}|L_{ij}|^2
=\Tr(\rho^2\sigma^{-1})$. The other identities follow by the same
expansion. Hence $X,Y$ are the two classical chi-squared divergences
of $P,Q$, and $b=\sum_{ij}\sqrt{P_{ij}Q_{ij}}$.

\newpage
\section{From the classical minimum to a matrix estimate}

The identities~\eqref{e:moments} illustrate a general fact. A classical
$f$-divergence is an average of a convex function $f$ of the probability
ratio, with $f(1)=0$. For the standard quantum extension based on Petz's
quasi-entropies~\cite{Petz,HP}, this average over the eigenbasis pairs
gives the quantum divergence~\cite{AJ}. The choice of extension matters.
For example, when $f$ is operator convex, meaning the convexity inequality
holds in the matrix order in every dimension, the maximal quantum
extension~\cite{HM} has a different classical representation based on
the eigenvectors of $\sigma^{-1/2}\rho\sigma^{-1/2}$~\cite{Lanier}.
The advantage of the pair $P,Q$ here is that its eigenbases also give
access to the matrix entries that determine $C$.

\subsection*{The classical bound}
Extremal questions about classical divergences often reduce to small
alphabets~\cite{HV,GSS}. In the present case a binary pair suffices for
the minimum of $b$ at given $X,Y$. Indeed, consider
\[
 T_\lambda=\sum_{P+Q>0}\frac{(P-Q)^2}{(1-\lambda)P+\lambda Q},
 \qquad 0\le\lambda\le1,
\]
where the sum runs over the index pairs and $P,Q$ denote the masses there.
Integrating $T_\lambda$ with weight $\lambda$ gives the relative entropy
$\sum_{P+Q>0} P\log(P/Q)$ in natural units~\cite{NiS}. Sason~\cite{Sason} bounds $T_\lambda$ by
$\big((1-\lambda)/Y+\lambda/X+\lambda(1-\lambda)\big)^{-1}$.
His Propositions 3 and 4 give a binary pair with the prescribed $X,Y$.
This pair attains the bound for every $\lambda$. To see why,
let $p,q$ be the probabilities of the first outcome and
$m=(1-\lambda)p+\lambda q$. Then
\[
 T_\lambda^{-1}
 =\frac{m(1-m)}{(p-q)^2}
 =\frac{1-\lambda}{Y}+\frac{\lambda}{X}+\lambda(1-\lambda).
\]
Here $X=(p-q)^2/[q(1-q)]$, and interchanging $p,q$ gives $Y$.

Changing the weight gives the affinity. For $p,q>0$, set
$\lambda=\sin^2\theta$ to obtain
\[
 \int_0^1\frac{(p-q)^2\sqrt{\lambda(1-\lambda)}}{(1-\lambda)p+\lambda q}
 \frac{\dd\lambda}{\pi}=\tfrac12(\sqrt p-\sqrt q)^2 .
\]
Summing yields $1-b$ on the right, so the binary pair minimizes $b$.
We next compute the minimum directly, in a form that will also control $C$.

\subsection*{A square with a free parameter}
Put $r=\sqrt{X/Y}$, $a=1+r$ and $s=\sqrt{a^2+X}$.
Then $a/s=k$. The choice of $r$ makes $r^3Y=rX$, so that
\[
 \E[(x+r)^3/x]=a^3+X+r^3Y=as^2.
\]
For $t>0$ set $D_t(x)=x-t\sqrt x+r$ and
$f_t(x)=x/(x+2t\sqrt x+r)$. Multiplying out gives
\begin{equation}\label{e:mom}
 R_t:=\E\frac{D_t(x)^2}{f_t(x)}
   =\E\left[\frac{(x+r)^3}{x}-3t^2(x+r)+2t^3\sqrt x\right]
   =as^2-3at^2+2t^3 b .
\end{equation}
The terms linear in $t$ cancel. At $t=s$ the right side is
$2s^3(b-k)$, proving $b\ge k$. For the commutator we need the
inequality at other values of $t$ as well.
\newpage
\section{The upper bound}

To use~\eqref{e:mom}, we look for a matrix whose entries contain $D_t(x)$.
The identity $\langle u_i,STv_j\rangle=\sqrt{p_iq_j}\,L_{ij}$ suggests
\[
 A_t=\rho-tST+r\sigma,\qquad
 \langle u_i,A_tv_j\rangle=q_jD_t(x_{ij})L_{ij}.
\]
Its trace gives $a-tb$. Its imaginary part is $-t(ST-TS)/(2\mathrm i)$
and has trace norm $tC/2$. Thus the two coefficients in~\eqref{e:test}
give both quantities we need.

\subsection*{Taking the trace against a unitary}
Let $U$ be any unitary matrix and write $U_{ij}=\langle u_i,Uv_j\rangle$.
Cauchy--Schwarz with weights $f_t(x_{ij})$ gives
\[
 |\Tr(U^*A_t)|^2
 =\left|\sum_{ij}q_j\overline{U_{ij}}D_t(x_{ij})L_{ij}\right|^2
 \le R_t\sum_{ij}q_j|U_{ij}|^2 f_t(x_{ij}).
\]
No division by $L_{ij}$ is involved. The second weights
$q_j|U_{ij}|^2$ again sum to one. The mean of $x$ under these weights
is $\sum_{ij}p_i|U_{ij}|^2=1$. Since
\[
 f_t''(x)=-\frac{3t\sqrt{x}/2+t^2+2r+3tr/(2\sqrt{x})}
                    {(x+2t\sqrt{x}+r)^3}<0,
\]
Jensen's inequality bounds the last sum by $f_t(1)=1/(a+2t)$.
Take $U=U_\theta$ from~\eqref{e:test} with $A=A_t$, maximize over
$\theta$, and substitute~\eqref{e:mom}. This gives
\begin{equation}\label{e:free}
 (a+2t)\big((a-tb)^2+t^2 C^2/4\big)\le as^2-3at^2+2t^3 b .
\end{equation}

\subsection*{Choosing the parameter}
Put $z=a/t$. Divide~\eqref{e:free} by $t^3$ and subtract the left
side from the right. The resulting polynomial is
\[
 (1+\phi)z^3-3z+2b-(z+2)\big((z-b)^2+C^2/4\big).
\]
Using $\phi B^2=(1-b)(1+B)$, it factors as
\[
 (z+2)\left((1-b)(b-B)-\frac{C^2}{4}\right)
   +\phi(z-B)^2\frac{(1+B)z+2B}{1+B}.
\]
The polynomial is nonnegative for every $z>0$. The second term is
nonnegative as well. If $z\ne B$, it can mask a negative value of
the first term. Choosing $z=B$ makes it vanish, which proves the
upper bound in Theorem~\ref{t:main}.

Finally, $z^2/(1+z)$ increases strictly from zero to infinity on $z>0$.
This proves uniqueness of $B$ and gives $B\le k$, because
$\phi k^2=(1-k)(1+k)$ and $k\le b$. In particular $0<B<1$.

\newpage
\section{Two levels for the maximum, three for the interval}\label{s:qubits}

We fix the two eigenvalues and vary the angle between the eigenvectors.
Choose the smaller eigenvalue $\epsilon$ so that
\[
  \epsilon=\frac{1-\sqrt{1-B^2}}2,\qquad
  0<\epsilon<\tfrac12,\qquad 2\sqrt{\epsilon(1-\epsilon)}=B.
\]
For $0\le w<1$ let $\Pi$ and $\Pi_w$
be the orthogonal projections onto $(1,0)^\top$ and
$(\sqrt w,\sqrt{1-w})^\top$. Thus $w$ is the squared cosine of the angle
between their ranges. Take
\[
 \rho=\epsilon\Id+(1-2\epsilon)\Pi,\qquad
 \sigma_w=\epsilon\Id+(1-2\epsilon)\Pi_w .
\]
Each state has eigenvalues $\epsilon,1-\epsilon$. Its square root is
obtained by taking the square roots of these two numbers. For instance,
\[
 \sqrt\rho=\sqrt\epsilon\,\Id+
   (\sqrt{1-\epsilon}-\sqrt\epsilon)\Pi .
\]

Denote the affinity, divergences and commutator norm of this pair by
$b_w,X_w,Y_w,C_w$. Since $\Tr(\Pi\Pi_w)=w$ and
$(\Pi-\Pi_w)^2=(1-w)\Id$, we obtain
\[
 b_w=B+(1-B)w,\qquad
 X_w=Y_w=\frac{4(1-B^2)}{B^2}(1-w).
\]
For the second identity use $X_w=\Tr(\sigma_w^{-1}(\rho-\sigma_w)^2)$.
For the commutator, the identity terms cancel and we are left with
\[
  \sqrt\rho\,\sqrt{\sigma_w}-\sqrt{\sigma_w}\,\sqrt\rho
  =(1-B)(\Pi\Pi_w-\Pi_w\Pi)
  =(1-B)\sqrt{w(1-w)}
  \begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
The two singular values are both $(1-B)\sqrt{w(1-w)}$, so
\[
 C_w^2=4(1-B)^2w(1-w).
\]
Set $u=(b-B)/(1-B)$. Then $0\le u<1$, $b_u=b$ and
$X_u=Y_u=4\phi$ by the defining relation for $B$. Substitution gives
$C_u^2=4(1-b)(b-B)$, as claimed.

\subsection*{Varying the commutator without changing the data}
If $u=0$, the interval consists only of zero. Suppose now that $u>0$.
For $1-u\le y<1$ put $w=1-(1-u)/y$. Give both states a third,
identical level of mass $1-y$. In block diagonal form the new states are
\[
  y\rho\oplus(1-y),\qquad y\sigma_w\oplus(1-y).
\]
Their affinity is $yb_w+1-y=b$ and their directed divergences are
$yX_w=yY_w=4\phi$, since $y(1-w)=1-u$. The squared norm is now
\[
 y^2 C_w^2=4(1-B)^2(1-u)(y-1+u).
\]
It starts at zero and increases linearly to the two-level maximum.
At $y=1$ we use the original qubits so that the states stay positive
definite. This completes the proof of Theorem~\ref{t:main}.

\paragraph{Example.}
Take $k=3/5$ and $b=19/27$. Then $B=1/2$ and $u=11/27$.
The two qubits give $C=4\sqrt{11}/27$. At $y=16/27$ the new pair
is diagonal and gives $C=0$. Halfway along the interval, at
$y=43/54$, the squared norm is half the maximum, so
$C=2\sqrt{22}/27$. At all three points the two divergences are
unchanged, both equal to $64/9$.

\newpage
\section{Near the minimum affinity}
At fixed $k$, the squared commutator norm must tend to zero as $b$ approaches $k$.
The optimal coefficient in a linear bound can be read off from the maximizing pair.

\begin{corollary}
Fix $0<k<1$ and put $\delta=b-k$. Then
\[
 \delta\ \ge\ \frac{2+k}{2}\left(\delta^2+\frac{C^2}{4}\right)
 \ \ge\ \frac{2+k}{8}\, C^2 .
\]
No larger coefficient of $C^2$ in the last bound works for every pair
with this $k$.
\end{corollary}
\begin{proof}
Set $t=s$ in \eqref{e:free}. Then the right side is $2s^3\delta$,
and the two terms in parentheses on the left are
$s^2\delta^2$ and $s^2 C^2/4$.
Dividing by $2s^3$ gives the first inequality.

To see sharpness, hold $k$ fixed and let $b$ decrease to $k$ through
the maximizing pairs. The root $B$ tends to $k$. Differentiating
$\phi B^2=(1-b)(1+B)$ at $b=k$ gives
\[
  \left.\frac{\dd B}{\dd b}\right|_{b=k}
  =-\frac{k(1+k)}{(1-k)(2+k)} .
\]
It follows that
\[
 \lim_{b\downarrow k}\frac{4(1-b)(b-B)}{b-k}
 =4(1-k)\left(1+\frac{k(1+k)}{(1-k)(2+k)}\right)
 =\frac{8}{2+k}.
\]
Thus any larger coefficient fails for these pairs sufficiently close to $b=k$.
\end{proof}

In particular, at fixed $k$ a small excess affinity $\delta$ forces
$C\le\sqrt{8\delta/(2+k)}$. The converse fails even at $C=0$.
The three-level construction
keeps any admissible $b>k$ fixed as $C$ decreases to zero.

\paragraph{Formal proof.}
The Lean theorem \texttt{AffinityThree.attainable\_interval} gives
the entire interval in Theorem~\ref{t:main}. The sharp coefficient is
\texttt{AffinityEnvelope.best\_slope} in \texttt{AffinityRange.lean}.
The proof starts from distinct positive definite matrices of trace one and
uses the moment and unitary estimates. Lean checks the fidelity comparison and the finite
mixture inequality separately. The main proof uses neither.

\paragraph{Lean proofs and examples.} \href{https://github.com/SamPetkov/affinity-commutator}{\texttt{github.com/SamPetkov/affinity-commutator}}.

\paragraph{AI assistance.}
AI systems assisted with the mathematical arguments, the search for prior
work, the Lean proofs and the preparation of this manuscript.

\end{document}